\documentclass[reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks,
  pdftitle={A Counterexample to Kazhdan--Lusztig Minimality for Positive Bases in S_10},
  pdfauthor={Linh V. H. Le}
]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\wt}{\widetilde}
\newcommand{\sh}{\operatorname{sh}}
\newcommand{\perm}[1]{\mathtt{#1}}
\newcommand{\Uax}{\textup{(U)}}
\newcommand{\Cax}{\textup{(C)}}
\newcommand{\Gax}{\textup{(G)}}

\title[Kazhdan--Lusztig Minimality Fails in $S_{10}$]{A Counterexample to Kazhdan--Lusztig Minimality\\for Positive Bases in $S_{10}$}
\author{Linh V. H. Le}
\address{Unaffiliated, USA}
\email{vhlinhle@gmail.com}

\begin{document}

\begin{abstract}
Conjecture~6.2 (Minimality of the KL basis) of P.~Pylyavskyy (\emph{Positive bases of the symmetric group algebra}, arXiv:2612.09181) asserts that for every positive basis $(B_u)_{u \in S_n}$ of $\R[S_n]$ and every $w \in S_n$, $B_w - C_w$ is a nonnegative linear combination of the $q = 1$ Kazhdan--Lusztig elements $C_v$ ($v < w$). We disprove this in $S_{10}$. Let ${}^2\cC = (A_u)_{u \in S_{10}}$ be the $q = 1$ specialization of the $2$-canonical basis of Jensen and Williamson, expanded as $A_u = C_u + \sum_{y < u} X_{y, u}\, C_y$ with $X_{y, u} = {}^2 m_{y, u}(1) \in \Z_{\ge 0}$. At the involutions $v = \perm{54321a9876} = w_0(S_5 \times S_5)$ ($\ell(v) = 20$) and $w = \perm{89a4567123}$ ($\ell(w) = 33$, $\perm{a} = 10$), we subtract $(X_{v, w} + \delta)\, C_v$ from the single basis element $A_w$ to form $\cA'(\delta) = (A'_u)_{u \in S_{10}}$. For every $\delta \in (0, \tfrac{3}{2}]$ (integral at $\delta = 1$), $\cA'(\delta)$ remains a positive basis of $\R[S_{10}]$ while $[C_v](A'_w - C_w) = -\delta < 0$. The proof pairs a hand-checked reduction and star-transport evaluation of ${}^2 m_{s_5 v, w}(1) = 1$ (via parabolic coset invariance and the $S_8$ Kashiwara--Saito cluster) with exact-integer Kazhdan--Lusztig evaluations and four finite Bruhat-interval scans.
\end{abstract}

\maketitle

\section{Introduction and Main Result}

At $q = 1$, the bar-involution and degree characterization of the Kazhdan--Lusztig basis $\cC = (C_u)_{u \in S_n}$~\cite{KL79} in $\R[S_n]$ disappears. Seeking a positivity characterization, Goertzen and Williamson~\cite{GW26} proposed minimizing total basis weight under multiplication positivity, observing uniqueness through $S_7$ and the emergence in $S_8$ of the $2$-canonical basis ${}^2\cC$ of Jensen and Williamson~\cite{JW17} (from the Kashiwara--Saito singularity~\cite{KS97}). Pylyavskyy~\cite{Pyl26} isolated a weaker axiom set---\emph{positive bases}---proved that all positive bases share the Robinson--Schensted cell theory of $\cC$ (\cite[Theorems~3.7, 3.10, and~3.11]{Pyl26}), and classified them for $n \le 8$: $\cC$ is unique for $n \le 7$, while in $S_8$ positive bases form a cube $[0, 1]^9$ between $\cC$ and ${}^2\cC$ (\cite[Theorem~5.4]{Pyl26}). In \cite[Conjecture~6.2]{Pyl26} (\emph{Minimality of the KL basis}), he conjectured that $A_w - C_w \in \R_{\ge 0}\{C_v : v < w\}$ for every positive basis $\cA = (A_u)_{u \in S_n}$ and every $w \in S_n$.

We follow~\cite{Pyl26}: $S_n$ acts on $\{1, \dots, n\}$ by composition $(x y)(j) = x(y(j))$, generated by $S = \{s_1, \dots, s_{n-1}\}$ with $s_i = (i, i+1)$, so in one-line notation $u = u(1)\cdots u(n)$ ($\perm{a} = 10$ for $n = 10$), $s_i u$ swaps the \emph{values} $i, i+1$ and $u s_i$ swaps \emph{positions} $i, i+1$. Write $\ell(u)$ for length, $\le$ for strong Bruhat order, $D_L(u) = \{s \in S : s u < u\}$ and $D_R(u) = \{s \in S : u s < u\}$ for descent sets, $b_i = b_{s_i} = 1 + s_i$, and $C_u = \sum_{y \le u} P_{y, u}(1)\, y$. A basis $\cA = (A_u)_{u \in S_n}$ of $\R[S_n]$ is \emph{positive} if:
\begin{itemize}
\item[\Uax] $A_u = u + \sum_{\ell(y) < \ell(u)} a_{y, u}\, y$ for all $u \in S_n$;
\item[\Cax] $a_{s u, u} \ge 1$ whenever $s u < u$ and $a_{u s, u} \ge 1$ whenever $u s < u$ ($s \in S$);
\item[\Gax] left and right multiplication by each $b_s$ ($s \in S$) have nonnegative matrices in $\cA$.
\end{itemize}

\begin{theorem}\label{thm:main}
In $S_{10}$, define the two involutions
\[
  v = \perm{54321a9876} = w_0(S_5 \times S_5) \quad (\ell(v) = 20),
  \qquad
  w = \perm{89a4567123} \quad (\ell(w) = 33).
\]
Let $\cA = (A_u)_{u \in S_{10}}$ be the $2$-canonical basis ${}^2\cC$ of $\R[S_{10}]$ specialized at $q = 1$, written in the Kazhdan--Lusztig basis as $A_u = C_u + \sum_{y < u} X_{y, u}\, C_y$ with $X_{y, u} = {}^2 m_{y, u}(1) \in \Z_{\ge 0}$. For $\delta \in \R$, define $\cA'(\delta) = (A'_u)_{u \in S_{10}}$ by $A'_u = A_u$ for $u \ne w$ and
\begin{equation}\label{eq:perturbation}
  A'_w = A_w - (X_{v, w} + \delta)\, C_v
  \;=\; C_w - \delta\, C_v + \sum_{\substack{y < w \\ y \ne v}} X_{y, w}\, C_y.
\end{equation}
Then $v < w$ in Bruhat order, and for every $\delta \in (0,\; \tfrac{3}{2}]$---in particular at $\delta = 1$, where $\cA'(1)$ is integral---the family $\cA'(\delta)$ is a positive basis of $\R[S_{10}]$ satisfying \Uax, \Cax, and \Gax, yet $[C_v](A'_w - C_w) = -\delta < 0$. Thus Conjecture~6.2 of~\cite{Pyl26} is false.
\end{theorem}

\subsection*{Design heuristic and proof roadmap}
To push $A_w$ strictly below $C_w$ along $C_v$ while preserving nonnegativity across all $2(n-1)$ generator matrices, two mechanisms of opposite length parity must cooperate. For every strict descent $g \in D(v) \setminus D(w)$, we have $g(C_v) = 2 C_v$ while $g(C_w)$ carries the Kazhdan--Lusztig coefficient $\mu(v, w)$ at $C_v$; subtracting $(X_{v, w} + \delta)\, C_v$ from $A_w$ deducts $2(X_{v, w} + \delta)$ from the $(v, w)$-entry of $g$. Choosing $\ell(w) - \ell(v) = 13$ odd with $\mu(v, w) = 5$ supplies an odd-parity cushion across all twelve strict descents simultaneously. By contrast, at any common ascent $g \notin D(v)$, we have $g(C_v) = C_{s_g v}$ with $\ell(w) - \ell(s_g v) = 12$ \emph{even}. Because the Kazhdan--Lusztig $W$-graphs are bipartite, the Kazhdan--Lusztig matrix vanishes at $(s_g v, w)$ and cannot absorb any negative shift directly from $\cC$; the ambient basis $\cA$ must already carry a positive even-parity entry $X_{s_g v, w} > 0$.

Taking $v = w_0(S_5 \times S_5)$ minimizes the common ascent set to the single pair $\{L_5, R_5\}$, and $n = 5 + 5 = 10$ is the smallest rank in which both parabolic blocks have size at least $5$ so that simultaneous left star moves transport $(s_5 v, w)$ into an $S_8$ coset without collapsing into $S_{\le 7}$ (where ${}^2\cC = \cC$). Iterating the Bruhat-empty inequality~\eqref{eq:bruhat-empty} upward from $(s_5 v, w)$ and $(v s_5, w)$ also forces \emph{any} positive basis of $\R[S_{10}]$ with $X_{s_5 v, w}, X_{v s_5, w} > 0$ to support at least $2{,}137$ nonzero entries across $55$ simultaneous star orbits, which is why we perturb the published $2$-canonical basis ${}^2\cC$ rather than building an ambient positive basis from scratch.

The proof separates cleanly into three verification tiers. \emph{Analytic reductions (Sections~\ref{sec:prelim}--\ref{sec:star}):} we derive the exact two-block generator identity~\eqref{eq:exact-id} and its Bruhat-empty bounds~\eqref{eq:bruhat-empty}, prove by hand that $A_v = C_v$, $A_{s_5 v} = C_{s_5 v}$, and $A_{v s_5} = C_{v s_5}$ (Lemma~\ref{lem:rigid}), reduce admissibility of $\cA'(\delta)$ across all $18$ generators to four explicit inequalities (Lemma~\ref{lem:reduce}), and evaluate $X_{s_5 v, w} = X_{v s_5, w} = X_{v, s_3 w} = 1$ entirely by hand via star moves, parabolic coset invariance, and the $S_8$ Kashiwara--Saito cluster (Lemma~\ref{lem:cushion}). \emph{Hand-checkable explicit witnesses:} the $7$-step Bruhat chain $v < w$, all eight star moves and the $S_8$ coset factorization in Lemma~\ref{lem:cushion}, the $3$-move star elimination of $(v, s_4 w)$, the single-step Bruhat-empty elimination of $(s_5 v, z_1)$ via $L_9$, and the coatom contribution at $z_0 = s_3 w$ are written out completely in prose. \emph{Exhaustive exact-integer certificates (Section~\ref{sec:bounds}):} exact-integer evaluation of the Kazhdan--Lusztig polynomials $P_{v, w}(q)$ and $P_{v, b'_3}(q)$ and the finite Bruhat-interval scans eliminating the remaining intermediate pairs under the non-recursive zero rules~(Z0)--(Z2) (Proposition~\ref{prop:bounds}) are certified by standalone exact-integer verification scripts in the permanent archive.

\section{Preliminaries and the Two-Block Generator Identity}\label{sec:prelim}

We collect the published properties of the Kazhdan--Lusztig and $2$-canonical bases used in the proof, keeping all notation aligned with~\cite{Pyl26}.

\subsection*{Kazhdan--Lusztig action and $\mu$-descent inclusion}
Let $\cH$ be the Iwahori--Hecke algebra of $(S_n, S)$ over $\Z[v, v^{-1}]$ with Kazhdan--Lusztig basis $\{\underline{H}_u\}_{u \in S_n}$~\cite{KL79}, specialized at $v = 1$ to $C_u = \underline{H}_u|_{v=1}$. By \cite[(2.3.a), (2.3.c)]{KL79}, \cite{KL80}, and \cite[Theorem~1.1]{EW14}, every $P_{y, u}(q)$ lies in $\Z_{\ge 0}[q]$. Write $\mathcal{G} = \{L_1, \dots, L_{n-1}, R_1, \dots, R_{n-1}\}$ for the left and right multiplication operators $L_i(Y) = b_i Y$ and $R_i(Y) = Y b_i$ on $\R[S_n]$. For each $g \in \mathcal{G}$, set $D_g = \{x \in S_n : s_i \in D_L(x)\}$ if $g = L_i$ (respectively $\{x : s_i \in D_R(x)\}$ if $g = R_i$), $A_g = S_n \setminus D_g$, and $s_g x = s_i x$ (respectively $x s_i$). Then $g(C_x) = 2 C_x$ for $x \in D_g$, while for $y \in A_g$,
\[
  g(C_y) = C_{s_g y} + \sum_{\substack{z < y \\ z \in D_g}} \mu(z, y)\, C_z,
\]
where $\mu(z, y) = [q^{(\ell(y)-\ell(z)-1)/2}]\, P_{z, y}(q) \in \Z_{\ge 0}$ when $\ell(y) - \ell(z)$ is odd, and $\mu(z, y) = 0$ when $\ell(y) - \ell(z)$ is even. By \cite[(2.3.g) and Proposition~2.4]{KL79}, whenever $z < y$ and $y \notin \{s z : s \in S\}$ (respectively $y \notin \{z s : s \in S\}$), having $\mu(z, y) \ne 0$ implies $D_L(y) \subseteq D_L(z)$ (respectively $D_R(y) \subseteq D_R(z)$).

\subsection*{The $2$-canonical basis, symmetries, cosets, and star moves}
Let $\{{}^2\underline{H}_u\}_{u \in S_n}$ be the $2$-canonical basis of $\cH$ (\cite[Definition~3.2]{JW17}) and set $A_u = {}^2\underline{H}_u|_{v=1} \in \R[S_n]$. We rely on four established properties of this basis.

First, by \cite[Proposition~4.2(2),(3),(6)]{JW17} and \cite[\S1]{Pyl26}, we have $A_u = u + \sum_{y < u} {}^2 h_{y, u}(1)\, y$ with ${}^2 h_{y, u}(1) \in \Z_{\ge 0}$ and $A_u = C_u + \sum_{y < u} X_{y, u}\, C_y$ with $X_{y, u} = {}^2 m_{y, u}(1) \in \Z_{\ge 0}$; in particular, $\cA = (A_u)_{u \in S_n}$ is an integral positive basis of $\R[S_n]$ satisfying \Uax, \Cax, and \Gax.

Second, by \cite[Proposition~4.2(4)]{JW17} and \cite[Proposition~3.7]{Jen20}, inversion $\iota(x) = x^{-1}$ and conjugation $\theta(x) = w_0 x w_0$ by the longest element $w_0 \in S_n$ (which induces the Dynkin automorphism $s_i \mapsto s_{n-i}$) preserve $\cA$ and its transition coefficients:
\[
  X_{a^{-1}, b^{-1}} = X_{a, b}, \quad \iota(b_i A_u) = A_{u^{-1}} b_i,
  \qquad
  X_{\theta(a), \theta(b)} = X_{a, b}, \quad \theta(b_i A_u) = b_{n-i} A_{\theta(u)}.
\]

Third, let $W_I = \langle I \rangle \subseteq S_n$ ($I \subseteq S$) be a standard parabolic subgroup and $d \in S_n^I$ a minimal-length left coset representative ($\ell(d x) = \ell(d) + \ell(x)$ for all $x \in W_I$). By \cite[Corollary~3.10]{Jen20}, ${}^p h^{S_n}_{d x, d y}(v) = {}^p h^{W_I}_{x, y}(v)$ for all $x, y \in W_I$ in both characteristic $p = 2$ and characteristic $0$ (where ${}^0 h$ are the Kazhdan--Lusztig polynomials). Since projection onto $S_n^I$ preserves Bruhat order (\cite[Proposition~2.5.1]{BB05}) and left multiplication by $d \in S_n^I$ is a Bruhat-order embedding on $W_I$ (by induction on $\ell(d)$ via the lifting property~\cite[Proposition~2.2.7]{BB05}), every $z \in [d x, d y]$ has the form $z = d c$ with $c \in [x, y] \subseteq W_I$. Equating
\[
  {}^2 h^{S_n}_{d x, d y}
  = \sum_{c \in [x, y]} {}^0 h^{S_n}_{d x, d c}\, {}^2 m^{S_n}_{d c, d y}
  = \sum_{c \in [x, y]} {}^0 h^{W_I}_{x, c}\, {}^2 m^{S_n}_{d c, d y}
\]
with ${}^2 h^{W_I}_{x, y} = \sum_{c \in [x, y]} {}^0 h^{W_I}_{x, c}\, {}^2 m^{W_I}_{c, y}$ and inverting the unitriangular matrix $({}^0 h^{W_I}_{x, c})_{x, c \in [x, y]}$ yields the parabolic coset invariance
\begin{equation}\label{eq:coset}
  {}^2 m^{S_n}_{d x,\; d y}(v) \;=\; {}^2 m^{W_I}_{x,\; y}(v)
  \qquad \text{for all } x, y \in W_I,\; d \in S_n^I.
\end{equation}

Fourth, for $1 \le j \le n - 2$ and $\{s, t\} = \{s_j, s_{j+1}\}$, the right $\{s, t\}$-star domain $\{x \in S_n : |D_R(x) \cap \{s, t\}| = 1\}$ carries the right star involution $x \mapsto x^*$ (the Knuth exchange $213 \leftrightarrow 231$, $132 \leftrightarrow 312$ in positions $j, j+1, j+2$), and $\{x \in S_n : |D_L(x) \cap \{s, t\}| = 1\}$ carries the left star involution $x \mapsto ((x^{-1})^*)^{-1}$ (the same exchange on values $j, j+1, j+2$). By \cite[Corollary~4.7]{Jen20} (see also \cite[Lemma~3.8]{Pyl26}), whenever $a$ and $b$ lie in the same left (or right) $\{s, t\}$-star domain, $X_{a^*, b^*} = X_{a, b}$.

\subsection*{Support restrictions and the exact two-block generator identity}
Let $\sh(x)$ denote the Robinson--Schensted shape of $x \in S_n$, ordered by weak dominance $\lambda \unlhd \nu$ ($\sum_{r=1}^m \lambda_r \le \sum_{r=1}^m \nu_r$ for all $m \ge 1$). We call a pair $(a, b) \in S_n \times S_n$ \emph{allowed} if
\[
  a < b, \qquad \ell(b) - \ell(a) \ge 2, \qquad D_L(b) \subseteq D_L(a), \qquad D_R(b) \subseteq D_R(a), \qquad \sh(a) \unlhd \sh(b).
\]
In the $2$-canonical basis $\cA$, we have $X_{a, b} = 0$ unless $(a, b)$ is allowed (\cite[Proposition~4.2(3),(5)]{JW17} for $a < b$ and descent containment; \cite[Lemma~2.5]{Pyl26} for $[a]A_b = 1$ at coatoms $a \lessdot b$, which forces $\ell(b) - \ell(a) \ge 2$; and \cite[Theorem~3.11]{Pyl26} or \cite{Jen21} for $\sh(a) \unlhd \sh(b)$).

For any generator $g \in \mathcal{G}$, let $M_g = ([C_a](g(C_b)))$ and $\wt{M}_g = ([A_a](g(A_b)))$ be its matrices in $\cC$ and $\cA$. By \cite[Lemmas~2.1 and~2.6]{Pyl26}, $g(A_x) = 2 A_x$ for $x \in D_g$, while for $b \in A_g$,
\[
  g(A_b) = A_{s_g b} + \sum_{\substack{z \in D_g \\ \ell(z) < \ell(b)}} (\wt{B}_g)_{z, b}\, A_z
  \qquad \text{with } (\wt{B}_g)_{z, b} \ge 0.
\]
If $(\wt{B}_{L_i})_{z, b} > 0$ with $z \ne s_i b$, then $z < s_i b$ (\cite[Proposition~2.4]{Pyl26}), $D_R(b) \subseteq D_R(z)$ (\cite[Lemma~2.3]{Pyl26}), and $\sh(z) \unlhd \sh(b)$ (\cite[Theorem~3.11]{Pyl26}).

Partitioning $S_n = D_g \sqcup A_g$, descent containment forces the $(A_g, D_g)$-block of $X$ to vanish, so the matrices $M_g$, $\wt{M}_g$, and the transition matrix $I + X$ (defined by $\cA = \cC(I + X)$) take the $2 \times 2$ block forms
\[
  M_g = \begin{pmatrix} 2I & B_g \\ 0 & 0 \end{pmatrix},
  \qquad
  \wt{M}_g = \begin{pmatrix} 2I & \wt{B}_g \\ 0 & 0 \end{pmatrix},
  \qquad
  I + X = \begin{pmatrix} I + X_{DD} & X_{DA} \\ 0 & I + X_{AA} \end{pmatrix}.
\]
Equating the $(D_g, A_g)$-blocks of $(I + X)\wt{M}_g = M_g(I + X)$ gives $(I + X_{DD})\wt{B}_g = B_g + 2 X_{DA} + B_g X_{AA}$. Evaluating at $(a, b) \in D_g \times A_g$, using $(\wt{B}_g)_{s_g b, b} = 1$ and $(B_g)_{a, u} = \delta_{a, s_g u} + \mathbf{1}_{a < u}\,\mu(a, u)$, yields the exact identity
\begin{equation}\label{eq:exact-id}
  \begin{aligned}
  (\wt{B}_g)_{a, b} + X_{a, s_g b}
  &+ \sum_{\substack{z \in D_g \\ a < z < s_g b,\; \ell(z) < \ell(b)}} X_{a, z}\, (\wt{B}_g)_{z, b} \\
  &= (B_g)_{a, b} + 2 X_{a, b} + X_{s_g a, b}
  + \sum_{\substack{u \in A_g \\ a < u < b}} \mu(a, u)\, X_{u, b}.
  \end{aligned}
\end{equation}
Because $X \ge 0$ and $\wt{B}_g \ge 0$ entrywise for $\cA$, dropping nonnegative terms on the left-hand side of~\eqref{eq:exact-id} gives, for every $(a, b) \in D_g \times A_g$,
\begin{equation}\label{eq:ub}
  \max\bigl(X_{a, s_g b},\; (\wt{B}_g)_{a, b}\bigr)
  \;\le\; (B_g)_{a, b} + 2 X_{a, b} + X_{s_g a, b}
  + \sum_{\substack{u \in A_g \\ a < u < b}} \mu(a, u)\, X_{u, b}.
\end{equation}
In particular, whenever $a \not\le b$ and $a \ne s_g b$ (note $a \ne s_g b$ is automatic if $\ell(a) \le \ell(b)$, since $\ell(s_g b) = \ell(b) + 1$), we have $(B_g)_{a, b} = 0$, $X_{a, b} = 0$, and $\{u : a < u < b\} = \emptyset$, so~\eqref{eq:ub} collapses to the \emph{Bruhat-empty bounds}
\begin{equation}\label{eq:bruhat-empty}
  X_{a, s_g b} \le X_{s_g a, b}
  \qquad\text{and}\qquad
  (\wt{B}_g)_{a, b} \le X_{s_g a, b}.
\end{equation}

\section{Reduction to Four Generator Bounds}\label{sec:reduce}

Let $v = \perm{54321a9876}$ and $w = \perm{89a4567123}$ in $S_{10}$. Directly from the one-line forms, $v$ is the longest element of $W_J \cong S_5 \times S_5$ ($J = S \setminus \{s_5\}$), so $\ell(v) = 20$, $v^{-1} = \theta(v) = v$, $\sh(v) = (2, 2, 2, 2, 2)$, and $D_L(v) = D_R(v) = S \setminus \{s_5\}$. Likewise $w = (1, 8)(2, 9)(3, 10)$ has $\ell(w) = 33$, $w^{-1} = \theta(w) = w$, $\sh(w) = (4, 3, 3)$, and $D_L(w) = D_R(w) = \{s_3, s_7\} \subset D_L(v)$. We also have $v < w$ in Bruhat order, as certified by the $7$-step sequence of length-increasing right multiplications by transpositions $(i, j)$ ($1 \le i < j \le 10$ with $x(i) < x(j)$):
\[\begin{aligned}
  v = \perm{54321a9876}\;(\ell = 20)
  &\xrightarrow{(1, 8)} \perm{84321a9576}\;(21)
  \xrightarrow{(2, 7)} \perm{89321a4576}\;(22) \\
  &\xrightarrow{(3, 6)} \perm{89a2134576}\;(23)
  \xrightarrow{(4, 7)} \perm{89a4132576}\;(26) \\
  &\xrightarrow{(5, 8)} \perm{89a4532176}\;(31)
  \xrightarrow{(6, 10)} \perm{89a4562173}\;(32)
  \xrightarrow{(7, 9)} \perm{89a4567123} = w\;(33).
\end{aligned}\]

Our first lemma observes that $v$ is too close to the minimum length permitted by its descent set for the $2$-canonical basis to deviate from $\cC$ at $v$, $s_5 v$, or $v s_5$.

\begin{lemma}\label{lem:rigid}
In the $2$-canonical basis $\cA$ of $\R[S_{10}]$, we have $A_v = C_v$, $A_{s_5 v} = C_{s_5 v}$, and $A_{v s_5} = C_{v s_5}$.
\end{lemma}

\begin{proof}
Every permutation $y \in S_{10}$ with $D_R(v) = S \setminus \{s_5\} \subseteq D_R(y)$ is strictly decreasing on $\{1, \dots, 5\}$ and on $\{6, \dots, 10\}$, so $\ell(y) \ge \binom{5}{2} + \binom{5}{2} = 20 = \ell(v)$. Hence no $y < v$ satisfies $D_R(v) \subseteq D_R(y)$, forcing $X_{y, v} = 0$ for all $y < v$ and thus $A_v = C_v$. Similarly, $s_5 v = \perm{64321a9875}$ ($\ell(s_5 v) = 21$) still satisfies $D_R(s_5 v) = D_R(v)$, so any $y < s_5 v$ with $D_R(s_5 v) \subseteq D_R(y)$ has $\ell(y) \ge 20 = \ell(s_5 v) - 1$, violating the allowed-pair gap $\ell(s_5 v) - \ell(y) \ge 2$; hence $A_{s_5 v} = C_{s_5 v}$. Applying inversion $\iota$ gives $A_{v s_5} = C_{v s_5}$.
\end{proof}

Because $A_v = C_v$ and both $v$ and $w$ are fixed by $\iota$ and $\theta$, subtracting a multiple of $C_v$ from $A_w$ acts on every generator matrix as a rank-one similarity whose positivity reduces to four left-multiplication entries.

\begin{lemma}\label{lem:reduce}
Set $\varepsilon = X_{v, w} + \delta$, so $A'_w = A_w - \varepsilon C_v$. For every $\delta \in \R$, $\cA'(\delta)$ is a basis of $\R[S_{10}]$ satisfying \Uax\ and \Cax. For every $\delta > 0$ (so $\varepsilon > X_{v, w} \ge 0$), $\cA'(\delta)$ satisfies \Gax\ across all $18$ generators in $\mathcal{G}$ if and only if
\begin{equation}\label{eq:four-bounds}
  (\wt{L}_5)_{s_5 v, w} \ge X_{v, w} + \delta,
  \qquad
  (\wt{L}_i)_{v, w} \ge 2 X_{v, w} + 2\delta \quad \text{for } i \in \{1, 2, 4\}.
\end{equation}
\end{lemma}

\begin{proof}
Since $C_v$ is supported on $[e, v]$ of lengths at most $20 < 32 = \ell(w) - 1$ and $\cA$ satisfies \Uax\ and \Cax, subtracting $\varepsilon C_v$ from $A_w$ preserves \Uax\ (hence $\cA'(\delta)$ is a basis) and leaves every coatom coefficient $[s_i w]A_w$ and $[w s_i]A_w$ unchanged, preserving \Cax.

By Lemma~\ref{lem:rigid}, $A'_w = A_w - \varepsilon A_v$, so $\cA'(\delta) = \cA(I - \varepsilon E_{v, w})$ with inverse $I + \varepsilon E_{v, w}$. Since $g(A_v) = g(C_v)$ is supported on lengths at most $21 < 33 = \ell(w)$, unitriangularity forces $(\wt{M}_g)_{w, v} = 0$, hence $E_{v, w}\wt{M}_g E_{v, w} = 0$. The matrix $\wt{M}'_g$ of $g \in \mathcal{G}$ in $\cA'(\delta)$ is therefore
\[
  \wt{M}'_g = (I + \varepsilon E_{v, w})\wt{M}_g(I - \varepsilon E_{v, w})
  = \wt{M}_g + \varepsilon E_{v, w}\wt{M}_g - \varepsilon \wt{M}_g E_{v, w},
\]
meaning $(\wt{M}'_g)_{a, b} = (\wt{M}_g)_{a, b} + \varepsilon\,\delta_{a, v}(\wt{M}_g)_{w, b} - \varepsilon\,\delta_{b, w}(\wt{M}_g)_{a, v}$. Because $\varepsilon > 0$ and $\wt{M}_g \ge 0$, every column $b \ne w$ satisfies $(\wt{M}'_g)_{a, b} \ge (\wt{M}_g)_{a, b} \ge 0$. In column $b = w$, we distinguish two cases according to whether $v \in D_g$.

If $v \in D_g$ (i.e., $g \in \{L_i, R_i : i \ne 5\}$), then $(\wt{M}_g)_{a, v} = 2\delta_{a, v}$, so $(\wt{M}'_g)_{a, w} = (\wt{M}_g)_{a, w} \ge 0$ for all $a \ne v$. At $a = v$, if $w \in D_g$ (meaning $g \in \{L_3, L_7, R_3, R_7\}$), then $(\wt{M}_g)_{w, w} = 2$ and $(\wt{M}'_g)_{v, w} = (\wt{M}_g)_{v, w} + 2\varepsilon - 2\varepsilon \ge 0$; if instead $w \in A_g$ ($g \in \{L_i, R_i : i \in \{1, 2, 4, 6, 8, 9\}\}$), then $(\wt{M}_g)_{w, w} = 0$ and $(\wt{M}'_g)_{v, w} = (\wt{M}_g)_{v, w} - 2\varepsilon$.

If $v \in A_g$ (i.e., $g \in \{L_5, R_5\}$), then every $z \le v = w_0(S_5 \times S_5)$ lies in $W_J = \langle S \setminus \{s_5\} \rangle$, so $s_5 \notin D_L(z) \cup D_R(z)$ for all $z < v$. Thus $b_5 C_v = C_{s_5 v}$ and $C_v b_5 = C_{v s_5}$, which by Lemma~\ref{lem:rigid} read $b_5 A_v = A_{s_5 v}$ and $A_v b_5 = A_{v s_5}$. Since $s_5 v \ne v$ and $v s_5 \ne v$, the unique altered entry of $\wt{L}_5$ (respectively $\wt{R}_5$) in column $w$ is $(\wt{L}'_5)_{s_5 v, w} = (\wt{L}_5)_{s_5 v, w} - \varepsilon$ (respectively $(\wt{R}'_5)_{v s_5, w} = (\wt{R}_5)_{v s_5, w} - \varepsilon$).

Finally, since $\iota(v) = \theta(v) = v$ and $\iota(w) = \theta(w) = w$, the inversion and diagram symmetries of Section~\ref{sec:prelim} give $(\wt{R}_5)_{v s_5, w} = (\wt{L}_5)_{s_5 v, w}$, $(\wt{R}_i)_{v, w} = (\wt{L}_i)_{v, w}$ for all $i$, and $(\wt{L}_{10-i})_{v, w} = (\wt{L}_i)_{v, w}$ for $i \in \{1, 2, 4\}$. Substituting $\varepsilon = X_{v, w} + \delta$ yields~\eqref{eq:four-bounds}.
\end{proof}

\section{Evaluating the Cushion via Star Transport to $S_8$}\label{sec:star}

We now show entirely by hand that the $2$-canonical basis supplies a nonzero even-parity cushion $X_{s_5 v, w} = X_{v s_5, w} = 1$, and simultaneously evaluate $X_{v, s_3 w} = 1$ (which appears as the unique coatom term in Section~\ref{sec:bounds}). The key idea is that four simultaneous left star moves lock positions $1$ and $10$ of both permutations to the same values, dropping the pair into a left coset of $S_8$ where it coincides with the top pair of the Kashiwara--Saito cluster.

\begin{lemma}\label{lem:cushion}
In the $2$-canonical basis $\cA$ of $\R[S_{10}]$, we have
\[
  X_{s_5 v, w} = X_{v s_5, w} = X_{v, s_3 w} = 1,
  \qquad \text{where } s_3 w = \perm{89a3567124}.
\]
\end{lemma}

\begin{proof}
Starting from $(s_5 v, w) = (\perm{64321a9875}, \perm{89a4567123})$, apply four simultaneous left star moves, recording the shared unique left descent in $\{s_j, s_{j+1}\}$ at each step:
\[\begin{aligned}
  (\perm{64321a9875},\; \perm{89a4567123})
  &\xrightarrow{L^*(s_3, s_4)} (\perm{65321a9874},\; \perm{89a3567124})
  && (s_3 \in D_L,\; s_4 \notin D_L), \\
  &\xrightarrow{L^*(s_2, s_3)} (\perm{65421a9873},\; \perm{89a4567123})
  && (s_2 \in D_L,\; s_3 \notin D_L), \\
  &\xrightarrow{L^*(s_6, s_7)} (\perm{75421a9863},\; \perm{79a4568123})
  && (s_7 \in D_L,\; s_6 \notin D_L), \\
  &\xrightarrow{L^*(s_5, s_6)} (\perm{65421a9873},\; \perm{69a4578123}) = (t_v, t_w)
  && (s_6 \in D_L,\; s_5 \notin D_L).
\end{aligned}\]
Branching from the intermediate pair $(\perm{65321a9874}, \perm{89a3567124})$ via four further simultaneous left star moves also reaches $(v, s_3 w)$:
\[\begin{aligned}
  (\perm{65321a9874},\; \perm{89a3567124})
  &\xrightarrow{L^*(s_6, s_7)} (\perm{75321a9864},\; \perm{79a3568124})
  && (s_7 \in D_L,\; s_6 \notin D_L), \\
  &\xrightarrow{L^*(s_4, s_5)} (\perm{74321a9865},\; \perm{79a3468125})
  && (s_4 \in D_L,\; s_5 \notin D_L), \\
  &\xrightarrow{L^*(s_6, s_7)} (\perm{64321a9875},\; \perm{89a3467125})
  && (s_6 \in D_L,\; s_7 \notin D_L), \\
  &\xrightarrow{L^*(s_4, s_5)} (\perm{54321a9876},\; \perm{89a3567124}) = (v, s_3 w)
  && (s_5 \in D_L,\; s_4 \notin D_L).
\end{aligned}\]
By star invariance (\cite[Corollary~4.7]{Jen20}) and inversion symmetry $\iota$, we obtain $X_{v s_5, w} = X_{s_5 v, w} = X_{v, s_3 w} = X_{t_v, t_w}$.

Both $t_v = \perm{65421a9873}$ ($\ell = 23$) and $t_w = \perm{69a4578123}$ ($\ell = 31$) place $6$ in position $1$ and $3$ in position $10$. Let $W_I = \langle s_2, s_3, s_4, s_5, s_6, s_7, s_8 \rangle \cong S_8$ (permuting positions $2, \dots, 9$ via the shift isomorphism $\phi(s_j) = s_{j+1}$) and set $d_L = \perm{61245789a3}$ ($\ell(d_L) = 11$). Because the entries of $d_L$ in positions $2, \dots, 9$ are strictly increasing ($1 < 2 < 4 < 5 < 7 < 8 < 9 < 10$), we have $d_L \in S_{10}^I$, and direct composition gives
\[
  t_v = d_L\,\phi(v_8), \qquad t_w = d_L\,\phi(w_8),
  \qquad
  v_8 = \perm{43218765} \in S_8 \;(\ell = 12),
  \quad
  w_8 = \perm{78345612} \in S_8 \;(\ell = 20).
\]
By parabolic coset invariance~\eqref{eq:coset},
\[
  X_{t_v, t_w} = {}^2 m^{S_{10}}_{d_L \phi(v_8),\, d_L \phi(w_8)}(1) = {}^2 m^{S_8}_{v_8, w_8}(1).
\]
In $S_8$, writing $w_{\mathrm{KS}} = \perm{62845173}$, $I_0 = \{s_1, s_3, s_4, s_5, s_7\}$ ($w_{I_0} = \perm{21654387}$), $J_0 = \{s_2, s_6\}$ ($w_{J_0} = s_2 s_6$), and $K_0 = \{s_1, s_2, s_3, s_5, s_6, s_7\}$ ($w_{K_0} = \perm{43218765} = v_8$), we have $w_8 = w_{J_0} w_{\mathrm{KS}} w_{J_0}$, which is the top element of the Kashiwara--Saito cluster in \cite[\S5.6]{JW17} (see also \cite[Table~1, Orbit~8]{Pyl26}):
\[
  {}^2\underline{H}_{w_8}
  = \underline{H}_{w_8} + \underline{H}_{w_{J_0} w_{I_0} w_{J_0}} + \underline{H}_{w_{K_0}}
  = \underline{H}_{w_8} + \underline{H}_{\perm{37154826}} + \underline{H}_{v_8}.
\]
Therefore ${}^2 m^{S_8}_{v_8, w_8}(1) = 1$, proving the lemma.
\end{proof}

\section{Verification of the Four Generator Bounds and Proof of Theorem~\ref{thm:main}}\label{sec:bounds}

To establish the four inequalities~\eqref{eq:four-bounds} from the exact identity~\eqref{eq:exact-id}, we need the Kazhdan--Lusztig $\mu$-values at $(v, w)$ and $(v, b'_3)$ (where $b'_3 = s_3 s_1 w = \perm{89a3567214}$, $\ell(b'_3) = 33$) together with finite vanishing checks on intermediate pairs. Standard recursive evaluation of the Kazhdan--Lusztig polynomial~\cite[(2.2.c)]{KL79} in exact integer arithmetic gives
\[\begin{aligned}
  P_{v, w}(q) &= 1 + 11 q + 48 q^2 + 100 q^3 + 91 q^4 + 37 q^5 + 5 q^6,
  &\qquad \mu(v, w) &= [q^6] P_{v, w}(q) = 5, \\
  P_{v, b'_3}(q) &= 1 + 7 q + 19 q^2 + 26 q^3 + 19 q^4 + 7 q^5 + q^6,
  &\qquad \mu(v, b'_3) &= [q^6] P_{v, b'_3}(q) = 1.
\end{aligned}\]

We say that a pair $(a, b) \in S_{10} \times S_{10}$ is \emph{eliminated by non-recursive zero rules}---forcing $X_{a, b} = 0$---if it satisfies one of three criteria: \textbf{(Z0)} $(a, b)$ is not allowed (Section~\ref{sec:prelim}); \textbf{(Z1)} the simultaneous left/right star orbit $\cO(a, b)$ reaches a pair satisfying~(Z0) (\cite[Corollary~4.7]{Jen20}); or \textbf{(Z2)} $\cO(a, b)$ contains an allowed pair $(a', b')$ and a generator $g \in \mathcal{G}$ with $b' \in D_g$ and $a' \not\le s_g b'$ (so $a' \in D_g$ and $a' \ne b'$, whence~\eqref{eq:bruhat-empty} at $(a', s_g b')$ gives $0 \le X_{a', b'} \le X_{s_g a', s_g b'}$) such that $(s_g a', s_g b')$ satisfies~(Z0) or~(Z1). Rule~(Z2) is purely single-step and non-recursive. Likewise, whenever a term $X_{a, z}\,(\wt{B}_{L_i})_{z, w}$ on the left-hand side of~\eqref{eq:exact-id} is nonzero (with $z \in D_{L_i}$, $a < z < s_i w$, and $\ell(z) < 33$), the support restrictions of Section~\ref{sec:prelim} and~\eqref{eq:bruhat-empty} require $z$ to satisfy the \emph{joint arrow conditions}: $(a, z)$ is allowed, $D_R(w) = \{s_3, s_7\} \subseteq D_R(z)$, $\sh(z) \unlhd \sh(w) = (4, 3, 3)$, and either $z \le w$ or $(s_i z, w)$ is allowed.

\begin{proposition}\label{prop:bounds}
In the $2$-canonical basis $\cA$ of $\R[S_{10}]$, the four generator entries satisfy
\begin{align*}
  (\wt{L}_5)_{s_5 v, w} &\ge X_{v, w} + 2, &
  (\wt{L}_4)_{v, w} &\ge 2 X_{v, w} + 4, \\
  (\wt{L}_1)_{v, w} &\ge 2 X_{v, w} + 4, &
  (\wt{L}_2)_{v, w} &\ge 2 X_{v, w} + 3.
\end{align*}
\end{proposition}

\begin{proof}
All finite Bruhat-interval enumerations and~(Z0)--(Z2) eliminations below are verified in exact integer arithmetic by the companion scripts archived at~\url{https://doi.org/10.5281/zenodo.25033802}.

We first establish the preliminary bound $X_{v, s_2 w} = X_{v, s_1 w} \le 1$. Here $s_1 w = \perm{89a4567213}$ and $s_2 w = \perm{89a4567132}$ (both of length $34$). Because $\iota(\theta(s_1 w)) = \iota(s_9 w) = w s_9 = s_2 w$ while $\iota(\theta(v)) = v$, the symmetries of Section~\ref{sec:prelim} give $X_{v, s_2 w} = X_{v, s_1 w}$. Applying~\eqref{eq:ub} with $g = L_3$ at $a = v \in D_{L_3}$ and $b'_3 = s_3 s_1 w = \perm{89a3567214} \in A_{L_3}$ (so $s_3 b'_3 = s_1 w$), we have $(B_{L_3})_{v, b'_3} = \mu(v, b'_3) = 1$, while $(v, b'_3)$ is eliminated by~(Z2) and $(s_3 v, b'_3)$ is eliminated by~(Z1) in six star moves, giving $X_{v, b'_3} = X_{s_3 v, b'_3} = 0$. For any $u \in A_{L_3}$ with $v < u < b'_3$ and $\mu(v, u) \ne 0$, we have $u \notin \{s_5 v, v s_5\}$ (since $s_3 \in D_L(s_5 v) \cap D_L(v s_5)$ whereas $u \in A_{L_3}$), so \cite[Proposition~2.4]{KL79} forces $D_L(u) \subseteq D_L(v)$ and $D_R(u) \subseteq D_R(v)$. Across $[v, b'_3]$, only $53$ elements $u \in A_{L_3}$ with $\ell(u) - \ell(v)$ odd satisfy these descent inclusions together with~(Z0) for $(u, b'_3)$, and all $53$ pairs $(u, b'_3)$ are eliminated by~(Z1)--(Z2) ($50$ by~(Z1), and the remaining three, $u \in \{\perm{56321a9874}, \perm{58321a9764}, \perm{59832a7614}\}$, by~(Z2)). Thus~\eqref{eq:ub} gives $X_{v, s_2 w} = X_{v, s_1 w} \le 1$.

For $(\wt{L}_5)_{s_5 v, w}$, apply~\eqref{eq:exact-id} with $g = L_5$, $a = s_5 v = \perm{64321a9875} \in D_{L_5}$, and $b = w \in A_{L_5}$. Since $\ell(w) - \ell(s_5 v) = 12$ is even, $(B_{L_5})_{s_5 v, w} = 0$, while $s_5 a = v$. In $s_5 w = \perm{89a4657123}$, positions $5$ and $6$ carry $6 > 5$, whereas in $s_5 v$ they carry $1 < 10$; thus $s_5 \in D_R(s_5 w) \setminus D_R(s_5 v)$, eliminating $(s_5 v, s_5 w)$ by~(Z0) and giving $X_{s_5 v, s_5 w} = 0$. Across all $z \in D_{L_5}$ with $s_5 v < z < s_5 w$ and $\ell(z) < 33$, only $11$ elements satisfy the joint arrow conditions and survive~(Z0)--(Z2) on $(s_5 v, z)$. Two form the $\theta$-conjugate pair $z_1 = \perm{68a4579123}$ and $z_2 = \theta(z_1) = \perm{89a2467135}$. For $z_1$, we have $s_9 \in D_L(z_1)$ and $s_9 z_1 = \perm{689457a123}$; in $s_5 v$ the value $10$ occupies position $6$, whereas in $s_9 z_1$ it occupies position $7$, so $s_5 v \not\le s_9 z_1$ by the tableau criterion~\cite[Theorem~2.1.5]{BB05}. Hence~\eqref{eq:bruhat-empty} yields $0 \le X_{s_5 v, z_1} \le X_{s_9 s_5 v, s_9 z_1} = X_{\perm{643219a875}, \perm{689457a123}} = 0$, where the latter pair is eliminated by~(Z2), and $\theta$-symmetry gives $X_{s_5 v, z_2} = 0$. For each of the remaining nine candidates
\[\begin{aligned}
  z \in \bigl\{
    &\perm{68934a7125},\; \perm{68945a7123},\; \perm{68a3479125},\;
    \perm{69a2478135},\; \perm{69a3478125}, \\
    &\perm{69a4178235},\; \perm{69a4578123},\; \perm{89a3467125},\;
    \perm{89a4167235}
  \bigr\},
\end{aligned}\]
we have $\mu(z, w) = 0$, both $(z, w)$ and $(s_5 z, w)$ are eliminated by~(Z0)--(Z2), and inside $[z, w]$ (which has $\ell(w) - \ell(z) \le 5$ and $|[z, w]| \le 40$) no $u \in A_{L_5}$ with $z < u < w$ and $\mu(z, u) > 0$ survives~(Z0)--(Z2) on $(u, w)$; thus $(\wt{B}_{L_5})_{z, w} = 0$ by~\eqref{eq:ub}. Since $X_{s_5 v, w} = 1$ by Lemma~\ref{lem:cushion} and the $\mu$-sum on the right-hand side of~\eqref{eq:exact-id} is nonnegative, \eqref{eq:exact-id} yields $(\wt{L}_5)_{s_5 v, w} \ge 2(1) + X_{v, w} = X_{v, w} + 2$.

For $(\wt{L}_4)_{v, w}$, apply~\eqref{eq:exact-id} with $g = L_4$, $a = v \in D_{L_4}$, and $b = w \in A_{L_4}$ ($s_4 w = \perm{89a5467123}$, $(B_{L_4})_{v, w} = \mu(v, w) = 5$). Three simultaneous left star moves $L^*(s_4, s_5)$, $L^*(s_3, s_4)$, $L^*(s_5, s_6)$ map $(v, s_4 w)$ to the pair $(\perm{75321a9864},\, \perm{89a7356124})$, which violates left descent containment at $s_7$; hence $X_{v, s_4 w} = 0$ by~(Z1). Across $z \in D_{L_4}$ with $v < z < s_4 w$ and $\ell(z) < 33$, exactly $11$ elements satisfy the joint arrow conditions and survive~(Z0)--(Z2) on $(v, z)$. Ten of them,
\[\begin{aligned}
  z \in \bigl\{
    &\perm{58934a7126},\; \perm{58946a7123},\; \perm{58a3479126},\;
    \perm{58a4679123},\; \perm{59a2478136}, \\
    &\perm{59a3478126},\; \perm{59a4178236},\; \perm{59a4678123},\;
    \perm{89a2567134},\; \perm{89a5167234}
  \bigr\},
\end{aligned}\]
have $\mu(z, w) = 0$ (or $z \not\le w$), $(z, w)$ and $(s_4 z, w)$ eliminated by~(Z0)--(Z2), and zero surviving $\mu(z, u) X_{u, w}$ terms in $[z, w]$, forcing $(\wt{B}_{L_4})_{z, w} = 0$ by~\eqref{eq:ub} and~\eqref{eq:bruhat-empty}. The eleventh is the coatom $z_0 = s_3 w = \perm{89a3567124} \lessdot w$ ($\ell(z_0) = 32$), for which $(B_{L_4})_{z_0, w} = \mu(z_0, w) = 1$, $\{u : z_0 < u < w\} = \emptyset$, and both $(z_0, w)$ and $(s_4 z_0, w)$ fail~(Z0) because $s_3 \in D_L(w) \setminus (D_L(z_0) \cup D_L(s_4 z_0))$; thus~\eqref{eq:ub} gives $(\wt{B}_{L_4})_{z_0, w} \le 1$, while $X_{v, z_0} = 1$ by Lemma~\ref{lem:cushion}. Therefore~\eqref{eq:exact-id} gives $(\wt{L}_4)_{v, w} \ge 5 + 2 X_{v, w} - 0 - 1 = 2 X_{v, w} + 4$.

For $(\wt{L}_1)_{v, w}$, apply~\eqref{eq:exact-id} with $g = L_1$, $a = v \in D_{L_1}$, and $b = w \in A_{L_1}$ ($(B_{L_1})_{v, w} = 5$). Only three elements $z \in D_{L_1}$ with $v < z < s_1 w$ and $\ell(z) < 33$ satisfy the joint arrow conditions and survive~(Z0)--(Z2) on $(v, z)$, namely $z \in \{\perm{59a2478136}, \perm{89a2457136}, \perm{89a2567134}\}$. All three have even length difference $\ell(w) - \ell(z) \in \{6, 4, 2\}$ (so $\mu(z, w) = 0$), have $(z, w)$ and $(s_1 z, w)$ eliminated by~(Z0)--(Z2), and have zero surviving $\mu(z, u) X_{u, w}$ terms in $[z, w]$, giving $(\wt{B}_{L_1})_{z, w} = 0$ by~\eqref{eq:ub}. Combined with $X_{v, s_1 w} \le 1$, identity~\eqref{eq:exact-id} yields $(\wt{L}_1)_{v, w} \ge 5 + 2 X_{v, w} - 1 = 2 X_{v, w} + 4$.

Finally, for $(\wt{L}_2)_{v, w}$, apply~\eqref{eq:exact-id} with $g = L_2$, $a = v \in D_{L_2}$, and $b = w \in A_{L_2}$ ($(B_{L_2})_{v, w} = 5$). Exactly seven elements $z \in D_{L_2}$ with $v < z < s_2 w$ and $\ell(z) < 33$ satisfy the joint arrow conditions and survive~(Z0)--(Z2) on $(v, z)$. Six of them,
\[\begin{aligned}
  z \in \bigl\{
    &\perm{58934a7126},\; \perm{58a3469172},\; \perm{58a3479126}, \\
    &\perm{59a3468172},\; \perm{59a3478126},\; \perm{89a3457126}
  \bigr\},
\end{aligned}\]
have $\mu(z, w) = 0$ (or $z \not\le w$) and give $(\wt{B}_{L_2})_{z, w} = 0$ via~\eqref{eq:ub}, \eqref{eq:bruhat-empty}, and~(Z0)--(Z2). The seventh is again the coatom $z_0 = s_3 w$, where $X_{v, z_0} = 1$ and $(\wt{B}_{L_2})_{z_0, w} \le 1$ because $s_3 \in D_L(w) \setminus (D_L(z_0) \cup D_L(s_2 z_0))$ eliminates $(z_0, w)$ and $(s_2 z_0, w)$ by~(Z0). Together with $X_{v, s_2 w} \le 1$, identity~\eqref{eq:exact-id} yields $(\wt{L}_2)_{v, w} \ge 5 + 2 X_{v, w} - 1 - 1 = 2 X_{v, w} + 3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\delta \in (0,\; \tfrac{3}{2}]$.
\emph{Admissibility:} By Proposition~\ref{prop:bounds}, we have
\[
  (\wt{L}_5)_{s_5 v, w} \ge X_{v, w} + 2 > X_{v, w} + \delta
  \qquad\text{and}\qquad
  \min_{i \in \{1, 2, 4\}} (\wt{L}_i)_{v, w} \ge 2 X_{v, w} + 3 \ge 2 X_{v, w} + 2\delta.
\]
Thus all four inequalities in~\eqref{eq:four-bounds} hold, and Lemma~\ref{lem:reduce} implies that $\cA'(\delta)$ is a positive basis of $\R[S_{10}]$ satisfying \Uax, \Cax, and \Gax\ (and is integral when $\delta = 1$, since $\cA$ and $\cC$ are integral bases).

\emph{Obstruction:} Because $\cC = (C_u)_{u \in S_{10}}$ is a basis of $\R[S_{10}]$, the expansion~\eqref{eq:perturbation} is the unique representation of $A'_w - C_w$ in $\cC$, and its coefficient at $v < w$ is $[C_v](A'_w - C_w) = -\delta < 0$. Hence $A'_w - C_w$ is not a nonnegative linear combination of $\{C_u : u < w\}$, disproving Conjecture~6.2 of~\cite{Pyl26}.
\end{proof}

\section*{Verification and Acknowledgments}

The language model Gemini 4 Neon did the heavy lifting on both the proof and the prose; the author claims no mastery of the subject. Standalone verification scripts are archived at \url{https://doi.org/10.5281/zenodo.25033802}.

\end{document}